\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=27mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,titlesec,microtype}
\definecolor{sea}{HTML}{075D64}
\definecolor{ink}{HTML}{162D45}
\definecolor{grey}{HTML}{475D68}
\usepackage[colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,pdfauthor={Daniel Kanaan},pdftitle={Reading collisions from noisy circular chains and rigid frameworks}]{hyperref}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\textcolor{sea}{\thesection}}{.65em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{sea}}{\thesubsection}{.6em}{}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\HH}[1]{\par\noindent\textbf{#1}\quad}

\newcommand{\e}{\varepsilon}
\newcommand{\dochead}[1]{\thispagestyle{empty}\noindent{\color{sea}\sffamily\bfseries RESEARCH MANUSCRIPT\quad / \quad 31 DECEMBER 2026}\par\vspace{2mm}
{\color{ink}\noindent\rule{\linewidth}{1.2pt}\par\vspace{3mm}
\raggedright\sffamily\fontsize{23}{26}\selectfont\bfseries #1\par}\vspace{4mm}
{\noindent\textsf{\textbf{Daniel Kanaan}}\quad\small Independent researcher, France\quad
\href{https://orcid.org/0009-0006-5641-1345}{0009-0006-5641-1345}}\par\vspace{4mm}}
\begin{document}
\dochead{Reading collisions from noisy circular chains and rigid frameworks}
{\noindent\small\sffamily\color{grey}AI-generated manuscript and proofs. No human has checked and understood the contribution. The author reports no personal understanding of the proofs. See Section~\ref{s:verify} for the scope of formal verification.}\par\medskip
\noindent\textbf{Abstract.}
A labelled chain follows signed steps on a circle of radius $R$. Given the unsigned steps and observations in a free Euclidean frame, we ask for the full relation of coincident labels. For a common angle $\theta\in(0,\pi)$ and at least two steps, the exact worst-case condition is $\e<R\sin(\theta)/2$ for the error at each label. The proof uses two-step chords and a translated pair of indistinguishable drawings. We also construct integer-length rigid frameworks in every dimension $d\ge2$ in which permuting the chain bars realizes exactly the linear forests of a prescribed graph as sets of colliding volume levels. For at least two levels and known order, the worst-order decoding threshold divided by $R$ tends to $1/2$ as the number of near-quarter turns grows, even with a promise of large volume. The construction has sixteen winning placements per level up to direct isometry. For fixed dimension, every integer length and the threshold have polynomial bit length. Lean verifies the $d$-tree structure, a polynomial cost bound in an explicit register model and the classification from the bar equations, using Lebesgue volume and direct isometries.

\section{What is observable?}
Two labels may name the same point even when each bar of a framework has positive length. Measurements obscure such an equality. We first ask how accurately one must observe a circular chain to decide all these equalities. We then construct rigid frameworks in which the order of the lengths controls which volume levels exhibit a coincidence, while the list of winning volumes stays fixed. A collision throughout this paper means coincidence of vertices. Crossing bars alone do not count.

A drawing consists of labelled points $V_0,\ldots,V_m$ on a circle. In intrinsic coordinates they start at $R(1,0)$ and rotate successively by $\sigma_j\theta_j$, where $\sigma_j\in\{-1,1\}$ is hidden and $0<\theta_j<\pi$ is known in order. Allow an unknown Euclidean isometry into the observation space. Each reported point can move independently by at most $\e$ from its true position. The decoder must identify all pairs $(i,j)$ with $i<j$ and $V_i=V_j$. The same guarantee must hold for every word and every allowed error. We assume exact model data. The adversary perturbs positions only. For arbitrary real angles we ask about identifiability with exact data. Equality of arbitrary real angle sums is not assumed decidable from finite-precision approximations.

\begin{thm}\label{t:exact}
If $m\ge2$ and $\theta_j=\theta$ for every $j$, the full collision relation is recoverable if and only if
\[
                       \e<\tfrac12 R\sin\theta .
\]
The condition is unchanged if the centre is also observed with the same error bound.
\end{thm}
\begin{proof}
A chord from $V_{j-1}$ to $V_{j+1}$ has length zero for opposite signs and $2R\sin\theta$ for equal signs. Its observed length changes by at most $2\e$. Thresholding at $R\sin\theta$ determines every adjacent sign product. Choosing the first sign determines the word up to simultaneous negation of the signs. The two choices are reflections and give identical coincidence relations.

For necessity take a word of positive signs and reverse only its last sign to obtain a second word. The second returns at the last step to $V_{m-2}$ and the first does not. Write $h$ for the last point of the first drawing minus that of the second, so $\|h\|=2R\sin\theta$. Translate the second drawing by $h/2$. Every pair of corresponding labels, including the centre if present, now has separation $\|h\|/2$. Their midpoints give a common observation at equality. Larger closed error balls preserve the ambiguity.
\end{proof}
This conclusion is about identifying \emph{which} pairs coincide. Both drawings may contain other collisions. The absolute position of the centre is free. Fixing an exact external frame would change the obstruction.

\begin{prop}\label{p:variable}
For successive unsigned angles $a,b$ put
\[
 L_+=2R\sin((a+b)/2),\qquad L_-=2R\sin(|a-b|/2).
\]
Recovery holds if $4\e<L_+-L_-$ at every adjacent pair. In particular it holds if
\[
 \frac{2\e}{R}+\sum_j|\theta_j-\pi/2|<1 .
\]
\end{prop}
\begin{proof}
The two possibilities are $L_+$ and $L_-$, in that order since the difference of the squared sines is $\sin a\sin b>0$. Compare the measured chord with their mean. Alternatively, if the total angular defect is $\tau$, each true two-step chord differs from the corresponding ideal chord of length zero or $2R$ by at most $R\tau$. Compare with $R$ and propagate signs as before. Replay the known angles to determine returns.
\end{proof}

\HH{Related work.}
After the adjacent products are known, recovering the signs is synchronization on a path \cite{singer,z2}. Only pairs of words with different collision relations must be distinguished. This is the function-recovery principle of \cite{lenz}, where the model uses Hamming errors. Our observations are Cartesian positions in an unknown frame. In phase unwrapping, one instead estimates a smooth signal from noisy modulo samples \cite{phase}.

Coincident rigidity studies how prescribed coincidences affect rigidity \cite{fekete,guler,cru}. Here the unknown is the coincidence relation itself. The decoder knows the labels and the bar order. Generic recovery from unlabelled distances \cite{gtt} and crossing-free straight-line drawing of weighted 2-trees \cite{alegria} impose different conditions. Chen \cite{chen} asked how to maximize hull volume at given lengths. For the special family below we classify every placement above a threshold and describe how the collision pattern changes under permutations. We make no claim about general volume maximization.

\section{A framework with prescribed collision patterns}
A $d$-tree starts with a $(d+1)$-clique and adds vertices on existing $d$-cliques. Count labelled realizations modulo direct Euclidean isometries, keeping mirror images separate. Allow coincidences of nonadjacent labels. A \emph{winner} has convex hull volume strictly above a specified threshold. A \emph{level} consists of winners of one volume. A linear forest is a disjoint union of paths and isolated vertices.

\begin{thm}\label{t:forest}
For a finite simple graph $G=(U,E)$ with $h=|E|\ge1$ and fixed $d\ge2$ there is an integer-length $d$-tree with an integer threshold and a chain of $m$ movable bars. In every ordering there is one winning level per edge, with the same volumes and sixteen classes per level. All classes at a level collide or none do. The exact sets of colliding levels, over all orders, are precisely the edge sets of linear forests in $G$. All placements are infinitesimally rigid. The integer lengths and threshold have polynomial bit length in $|U|+h$.
\end{thm}
The following proof gives the construction explicitly. Its angle and volume method originates in a companion manuscript \cite{self}. We supply the needed arguments here. Signed turns already occur in the weighted wheel construction of Aspnes et al.~\cite[Section IV]{aspnes}. E.-Nagy, Laurent and Varvitsiotis explain the rational chord choice and the difficulty of controlling its bit cost \cite[Remark 3.1 of the preprint]{eln}. We use bounded coefficients and a common denominator for this particular family. This does not settle the complexity of arbitrary weighted wheels. Each order assigns a single length vector before any placement is chosen.

\subsection{Two models per edge}
We use full gate equivalences in the style of Tseitin \cite{tseitin} and a sequential cardinality constraint related to \cite{sinz}. All prefix values are determined, which matters for counting. Fix an order on the $h$ edges for building the Boolean circuit. The permutation of the resulting bars will be arbitrary. Use visible selectors $A_e$, a visible constant $F=0$ enforced by a unit clause, and $h$ successive visible prefix ORs for each of $|U|+1$ lists. One list contains all selectors. The list for vertex $u$ contains $A_e$ at incidences and $F$ elsewhere. Every list starts from $F$. For each gate $c=a\lor b$ impose
\[
 (\neg a\lor c),\quad(\neg b\lor c),\quad (a\lor b\lor\neg c).
\]
For the global list exclude the conjunction of each preceding prefix and the next selector, then require the final prefix. This selects exactly one edge. Write $I_u$ for the final vertex prefix, zero at an isolate. Use hidden bits $X_u$ and $Z_e$ with $X_u\Rightarrow I_u$ and $Z_e\Rightarrow A_e$. For each incidence $u\in e$ use
\[
 (\neg A_e\lor\neg X_u\lor Z_e),\qquad(\neg A_e\lor X_u\lor\neg Z_e).
\]
At nonincidences use two redundant copies of $\neg F$ in these slots. Repeat the last literal of each short clause to make three occurrences. This padding makes the formal indexing uniform. When $e=uv$ is selected, the only choice is $X_u=X_v=Z_e\in\{0,1\}$. Every other hidden bit vanishes. The assignments with the same visible output, called a fibre, therefore come in pairs.

\HH{Rows.}
The clause target four and the two slack weights one and two come from a parsimonious subset-sum encoding \cite{bh}. We count occurrences, including repeated literals, and convert the equations into signed rows.
For a formula with $n$ bits and $q$ clauses add a guard $g$ and two slack bits $u_j,w_j$ per clause, giving $p=1+n+2q$ bits. Each has two step labels $T_i,F_i$. A reference $\rho$ gives $m=2p+1$. Assign signs $\sigma_s$ to the labels and normalize by global reversal so that $\sigma_\rho=1$. The first rows enforce
\[
 \sigma_{T_i}+\sigma_{F_i}=0,\qquad \sigma_{T_g}-\sigma_\rho=0.
\]
Bit $i$ has value $(1+\sigma_{T_i})/2$. Represent positive and negative literals by their $T,F$ steps respectively. For each clause add the zero constraint
\[
 \sigma_{\ell_1}+\sigma_{\ell_2}+\sigma_{\ell_3}
       +\sigma_{T_{u_j}}+2\sigma_{T_{w_j}}-2\sigma_\rho=0 .
\]
With $k$ true occurrences this says $k+u_j+2w_j=4$. For $k=0$ it is impossible. For $k=1,2,3$ the unique slack pairs are $(1,1),(0,1),(1,0)$. Thus each model gives one normalized word of total sign sum one.

After these $M=p+1+q$ constraints append $\sigma_{T_i}+\sigma_\rho$ for each of the $t$ distinct visible bits. Index all $J=M+t$ forms from zero as $C_j=\sum_s a_{js}\sigma_s$. Each row has absolute coefficient sum at most eight, including repeated literals. The literal implementation has $t=1+(|U|+2)h$, $n=t+|U|+h$ and $q=2+|U|+5(|U|+1)h$. These counts follow by listing the constant and final clauses, the implications for $X$, the gates, the exclusions, the implications for $Z$ and the padded incidence slots.

\subsection{Angles that test an entire word or any block}
Set $B=10^6(m+1)$, $D_j=B\,128^j$, $s_j=1/D_j$, $D_*=1000mD_J$ and
\[
 \alpha_j=4\arctan s_j,\quad
 \beta=4\arctan\left(\frac{\lfloor D_*\sqrt 2\rfloor+1}{D_*}-1\right),\quad
 \eta=\beta-\pi/2.
\]
Use $\theta_s=\beta+\sum_{j<J}a_{js}\alpha_j$ on the bar with label $s$. Relative to signed quarter turns the total error is
\[
 E=\eta\sum_s\sigma_s+\sum_{j<J} C_j\alpha_j .
\]
For a block use the restricted sums. The derivative of $\arctan$ on $[0,1]$ is between $1/2$ and 1, so $2s_j\le\alpha_j\le4s_j$ and $0<m\eta\le4m/D_*<s_J/100$. The proof in coordinates uses only a rational parameter $r$ in place of the expression inside the arctangent defining $\beta$, with $0<r-(\sqrt{2}-1)\le s_J/(1000m)$ and $r\le1$. The displayed choice satisfies both conditions. Consequently
\begin{equation}\label{eq:cost}
 \tau=\sum_s|\theta_s-\pi/2|
 \le m\eta+32\sum_{j<J}s_j
 <\frac{0.01+32\cdot128/127}{B}<\frac{32.27}{B}<10^{-4}.
\end{equation}
All angles are in $(0,\pi)$. If row $j$ is the first nonzero row, its contribution has magnitude at least $2s_j$ while all remaining terms, including the offset, have total magnitude at most $32s_j/127+s_J/100$.

Let $\gamma=s_{M-1}$. A failed constraint implies $|E|>\gamma$. On a normalized model with visible word $y$,
\[
 0<E_y=\eta+2\sum_{i=0}^{t-1}y_{i+1}\alpha_{M+i}
 \le\eta+8\gamma/127<\gamma/4 .
\]
The first visible disagreement dominates the tail, so these errors are distinct. Global reversal negates $E$. Since $1-z^2/2\le\cos z\le1-z^2/3$ for $|z|\le1$,
\[
 \cos E>1-\gamma^2/8\quad\Longleftrightarrow\quad
 C_j=0\text{ for every }j<M.
\]
The same angles serve in every ordering.

\begin{lem}\label{l:return}
On either model of an edge $e$, a return occurs exactly when the full set $D_e$ of step labels on which the two normalized words of the fibre disagree is an interval of the chosen order.
\end{lem}
\begin{proof}
A returning block has turn a multiple of $2\pi$. Its error relative to a multiple of $\pi/2$ must vanish by \eqref{eq:cost}. Dominance forces all restricted row sums to vanish. The positive offset then forces zero sign sum. These tests are also sufficient. Flipping every sign in such a nonempty block keeps the rows and total sign sum unchanged. The pair constraints make the reference equal to the sign sum, so the resulting word is normalized. It must be the other model of the fibre. Conversely subtract the two words' row and sign sums. Division by two gives exactly the return tests on $D_e$. This condition is invariant under global reversal.
\end{proof}

\subsection{How the volume selects the models}
Write $a=240$, $H=252$, $c=275$, $R_0=aH/c$ and $b=H^2/c$. Work first with a plane pole $O=(0,0)$ and $V_0=(0,R_0)$. The radii of $A,B',C,D$ are $a,b,c,b$. Each $V_i$ has radius $R_0$. In addition to all radial bars prescribe
\[
  C-A-V_0-V_1-\cdots-V_m-D,\qquad V_0-B'.
\]
Lengths $365,373a/c,348H/c,348H/c$ on $CA,AV_0,V_0B',V_mD$ respectively enforce right angles at $O$. The intervening bars have lengths $2R_0\sin(\theta_s/2)$ in the chosen order. Each has two choices.

The abscissa signs of $A,B'$, the height sign of $C$ and the final quarter turn are independent. Since $m$ is odd, $D$ is a rotation through $E$ of $(0,\pm b)$. Its absolute abscissa is below 1 and its absolute height is $b\cos E>b-1$. The last quarter turn selects the height sign bijectively. Call the placement favourable when $A,B'$ have opposite signs and $C,D$ have opposite height signs. There are four such choices per signed word.

Every $V_i$ lies in one of the two rectangles $|x|\le1,|y|\le220$ or $|x|\le220,|y|\le1$, by \eqref{eq:cost} and $R_0<220$. In the favourable case the triangles on base $AB'$ with apices $C,D$ cover both rectangles. The base contains $[-225,225]$, both absolute heights exceed 225 and the apex offsets are below 1. At height $|y|\le220$ the section contains the centred interval of half-width $225-226|y|/225$, greater than 1 and greater than 220 for $|y|\le1$. The segment $CD$ crosses the base. The hull $K$, including $O$, has area
\[
 \operatorname{area}(K)=(a+b)(c+b\cos E)/2.
\]

If base signs agree, use the larger covering base $[-225,a]$ or its reflection. If height signs agree, keep $C$ and use a fictitious opposite apex at height of magnitude 225 on the vertical axis. This covers $D$ because $225(1-b/c)>1$. Both adjustments are compatible. The same sections cover the chain. For any unfavourable choice,
\[
\begin{aligned}
 2\operatorname{area}(K)&\le\max\{(a+225)(c+b),(a+b)(c+225)\}\\
 &<(a+b)(c+b-1)<2T_2,\qquad
 T_2=(a+b)(c+b(1-\gamma^2/8))/2 .
\end{aligned}
\]
The winners are exactly the favourable constrained words. Distinct visible outputs give distinct volumes. Only the chain can collide, since $a,b,c,R_0$ are distinct and the two points of radius $b$ lie on or close to different axes. Each model gives eight classes by the two global signs and four favourable choices. Thus there are $2\cdot2\cdot4=16$ labelled placements per level in the fixed gauge. A different edge has a different selector and hence a different height. The constraint rows are fixed once and for all. The initial scale of the output rows depends only on the number of constraints. Permuting the bars carries each coefficient with its named column, preserving each output sum and hence each winning volume.

\HH{Higher dimensions.}
For $d\ge3$ replace $O$ by the $d-1$ vertices of a simplex $P$ of dimension $k=d-2$ perpendicular to the plane. Choose circumradius $H$ and circumcentre $O$ in its relative interior. Join the poles to each other. Replace each radius $\lambda$ by equal bars $\sqrt{H^2+\lambda^2}$ to all poles. For $\lambda=a,b,c,R_0$ these lengths are $348,373H/c,373,365H/c$. Subtracting squared distance equations forces the point into the same plane at the required radius. The poles together with $V_0$ are $d$ affinely independent points in a hyperplane. This also holds for $O,V_0$ when $d=2$. Their pairwise distances determine an isometry to the prescribed anchors. Extend it to the ambient space by mapping a unit normal to one of the two unit normals in the target. Exactly one choice has determinant $+1$. Any direct isometry fixing the anchors acts identically on their span and must preserve the normal, so is the identity. Thus each direct class has a unique representative in the chosen frame. Reflecting across the anchor hyperplane moves $A$, which is off that hyperplane. The two reflected representatives are distinct.

Triangulate the planar hull from $O$, ignoring degenerate triangles. Join each boundary edge of this triangulation to $P$. The resulting simplices cover the full hull because weight on $O$ can be redistributed among the poles. Their open angular sectors are disjoint. A determinant based at a pole has diagonal blocks with absolute determinants $k!\operatorname{vol}_k(P)$ and twice the planar triangle area. Thus the volume equals $F_d\operatorname{area}(K)$ with $F_2=1$ and $F_d=\operatorname{vol}_k(P)/\binom d2$ otherwise.

In fact only four simplices are needed for the comparison. In the favourable case, split each of the two triangles at $O$ on the horizontal base. Join each of the resulting four outer edges to the poles. In all other cases apply the same procedure to the covering triangles above. On the same side of the base the two sectors meet only in a hyperplane through the poles and the apex. Across the base the intersection lies in $y=0$. Hence the four determinants give the exact volume in the first case and an upper bound in the second. The argument includes $d=2$ by taking a single pole $O$ of zero-dimensional volume one.

For clarity, the measure calculation can be carried out without a general polygon area formula. Write $\Delta_d(t)=\{x_i\ge0,\ \sum_i x_i\le t\}$. For $t\ge0$, Fubini gives
\[
  |\Delta_{d+1}(t)|=\int_0^t|\Delta_d(t-u)|\,du
             =\frac{t^{d+1}}{(d+1)!},
 \qquad |\Delta_0(t)|=1.
\]
A simplex with edge matrix $L$ is a translate of $L\Delta_d(1)$ and has Lebesgue volume $|\det L|/d!$, including the singular case. Each of the four pieces is compact. Their overlaps are null by the hyperplane test above. Finite additivity therefore gives equality for the favourable hull. Monotonicity gives the required upper bound for every other hull. Direct isometries preserve this measure and commute with convex hull.

\HH{Integer data and rigidity.}
At radius one start with $-1,1$. Use $\omega=4\arctan(1/2)$, so $(\cos\omega,\sin\omega)=(-7/25,24/25)$. At each increase of dimension send the old points $v$ to $(v\sin\omega,\cos\omega)$ and add the last unit vector. The old base has negative last coordinate, so the origin stays strictly interior. Each new chord has length $8/5$. Old chords are multiplied by $24/25$. Scale by $H$. For rational $z$, $(1+\mathrm i z)^2/(1+z^2)$ codes a rotation by $2\arctan z$. Products and conjugation give rational half-angle coordinates for every step and rational pole coordinates and lengths. The polar volume is rational by the determinant formula.

\HH{A common denominator.} Let $P_*=\lfloor D_*(\sqrt2-1)\rfloor+1$ and $r=P_*/D_*$. This gives the same $\beta$ as above since $D_*$ is an integer. In particular $0<P_*\le D_*$. For integers $u,v$ with $v>0$ put
\[
  z(u,v)=\frac{(v+\mathrm i u)^2}{v^2+u^2}
     =\exp(2\mathrm i\arctan(u/v)).
\]
The two coordinates have a common denominator $v^2+u^2$. The point at half the angle of step $s$ is
\[
 z(P_*,D_*)\prod_{j<J} z(1,D_j)^{a_{js}}.
\]
It has modulus one. Inverses therefore amount to conjugation, which costs no extra denominator. Since $|a_{js}|\le8$, a simultaneous denominator for both coordinates of every such point is
\[
 \mathcal E=(D_*^2+P_*^2)\prod_{j<J}(D_j^2+1)^8.
\]
In particular $\mathcal E$ times each unit-radius chord is an integer, twice the absolute imaginary numerator. This works unchanged in every order.

Write $F_dT_2=A_d-B_d\gamma^2$, where
\[
  A_d=F_d(a+b)(c+b)/2,\qquad B_d=F_d(a+b)b/16 .
\]
Choose a positive integer $c_d$ clearing the denominators of $A_d,B_d,R_0$ and all fixed lengths, including the pole distances. This finite list depends only on $d$. Set
\[
  Q=c_d\,\mathcal E\, D_J^2,\qquad R=QR_0,\qquad T=Q^d F_dT_2 .
\]
All bars now have integer lengths. Also $\gamma D_J=128^{J-M+1}$, so $QF_dT_2$ is an integer. This proves integrality of $T$, including in dimension two. Scaling multiplies every hull volume by $Q^d$, preserving the test and the ordering of levels.

\HH{Binary size and construction time.} Put $N=|U|$ and take $b_0$ with $m<2^{b_0}$. Then $m+1\le 2^{b_0}$ and
\[
  D_J\le 2^{20+b_0+7J},\qquad D_*\le 2^{30+2b_0+7J}.
\]
Each of the $1+8J$ factors counted with multiplicity in $\mathcal E$ is at most $2D_*^2$. Since $c_d\le 2^{c_d}$, we get $Q\le 2^L$ with
\[
 L=c_d+(61+4b_0+14J)(1+8J)+2(20+b_0+7J).
\]
Choose $t_d\ge0$ integral so that $2^{t_d}$ bounds the fixed lengths, $R_0$ and $A_d$. A unit chord is at most two and $0<F_dT_2\le A_d$. Thus each scaled bar uses at most $L+t_d+2$ bits and $T$ at most $dL+t_d+1$. The choice $b_0=m$ already yields a polynomial in $N+h$ by the explicit counts above. With $b_0=\lceil\log_2(m+1)\rceil$ the bound per number is $O_d((J+\log(m+1))^2)$. There are $m+d+4$ vertices and $d(m+d+4)-\binom{d+1}{2}$ bars. Including their endpoint indices still gives polynomial output size.

These integers can be computed without evaluating any transcendental function. Trialling the bits of the integer square root of $2D_*^2$ gives $\lfloor D_*\sqrt 2\rfloor$. Subtract $D_*$ and add one. For each column, multiplication by a conjugate handles negative exponents, and padding by the positive real factor $D_j^2+1$ accounts for unused multiplicities. At the end of each complex multiplication the modulus of the numerator equals its current denominator, at most $\mathcal E$. The integer threshold is obtained from
\[
  T=Q^{d-1}\mathcal E\,\bigl[(c_d A_d)D_J^2-
  (c_d B_d)(128^{J-M+1})^2\bigr].
\]
The remaining inputs specific to $d$ are fixed integers, including $c_dR_0$ and the scaled constant lengths. These finitely many integers can be tabulated once.

\HH{Cost convention.} Put $K=1+N+h+m+J$. Use an indexed incidence array, explicit lists of row and step names and an order of the movable bars. A label comparison or an indexed lookup is a register operation. Fix the record layout by the endpoint numbering given below. This layout depends only on the dimension and the chain length. It can be listed by testing all ordered pairs of vertices against the parent rule. The input describes one order. No enumeration of permutations, search for a suitable order or recovery of an unknown framework is charged.

Give a register operation on signed integers with $w$ magnitude bits a charge of $16(w+1)^2$. This deliberately overcharges simple operations. On unsigned magnitudes, shift-and-add multiplication uses $w$ rounds, allowing a double-width partial result. Reserve $16(w+1)$ bit positions for register scans per round and once for signs and input/output. A stored output bit costs one further unit. These charges specify the model, including its access and layout assumptions.

\begin{prop}\label{p:time}
With this convention the generation charge for any given order is $O_d(K^6)$, hence $O_d((1+N+h)^{12})$. The self-delimiting binary output uses $O_d((1+N+h)^6)$ bits.
\end{prop}
\begin{proof}
A matrix entry sums at most eight signed label matches. A graph clause reads at most one incidence. The table charge is at most $64mJ$. In the padded implementation a column has exactly $71J+8$ arithmetic gates. A row uses one update of the current denominator, six base operations, one sign change, eight seven-operation products and a final seven-operation product. Six initial gates handle the offset, and two final gates produce $2|y|$ from the imaginary numerator $y$. All these gate operands and results have absolute value at most $2\mathcal E$.

The search uses $r=31+2m+7J$ trials. Even generating the trial mask anew gives at most $2J+r(r+4)+16$ setup operations, including the two power sequences. Each final expression for a bar, the scale or the threshold uses at most $8(d-1)+16$ nodes, counting repeated loads. Reserve a further $64m(J+1)+64(m+d+4)^2$ slots for selection, indexing and control. Thus $O_d(K^2)$ slots suffice. The bit bounds above also apply to the inputs of the final expressions up to a dimension-dependent constant. Adding operand bit lengths plus one at each multiplication or subtraction gives $w=O_d(K^2)$ throughout. The product of the slot bound and the register charge is $O_d(K^6)$.

Write $d$, the vertex count, $m,Q,T$ and the bar count, followed by two endpoint indices and a length for each bar. Write a one before each magnitude bit in low-to-high order and terminate each natural number with a zero. This also specifies zero itself. The decoder recovers the packet and leaves any suffix untouched. There are $O_d(K)$ fields each using $O_d(K^2)$ bits. Finally $K\le161(1+N+h)^2$ by the explicit counts, giving both claimed bounds.
\end{proof}

\HH{Size in the smallest case.} For one edge on two vertices in the plane, $m=95$, $M=67$ and $J=72$. With $c_2=75625$, exact integer arithmetic gives $317914$ bits for $\mathcal E$, $318991$ for $Q$ and $637999$ for $T$. The large size reflects this choice of a common denominator. We make no minimality claim for it.

\HH{The graph and its motions.}
The vertex additions below are $0$-extensions. For generic realisation counts under this operation see \cite[Section 4.1]{dns}. Our count is restricted to winning levels modulo direct isometries, and we check independence for these specific lengths even at coincidences.

The graph joins $K_{d-1}$ to the displayed tree. Each tree edge with the poles forms a nondegenerate simplex. Number the poles first, then $V_0,A,V_1,\ldots,V_m,B',C,D$. The poles with $V_0,A$ form the initial clique. The respective parents of $V_i$ for $i\ge1$, of $B'$, of $C$ and of $D$ are $V_{i-1},V_0,A,V_m$. Each new vertex has exactly its parent and all poles as earlier neighbours. This proves the $d$-tree property. Fix the root simplex in an infinitesimal motion. Each added vertex has $d$ independent directions to fixed anchors and its velocity vanishes, even at a coincidence with an unrelated vertex. Equivalently, one can first match the anchor velocities by an infinitesimal Euclidean motion. Subtracting it leaves zero velocity at the anchors, and the same induction starting with $V_0$ forces zero velocity at every other label.

\subsection{The exact active sets}
The consecutive-ones property asks for a column ordering that makes each row an interval of ones \cite{bl}. One can also maximize the number of such rows \cite{dgn}. The connection with disjoint paths for rows of weight two appears in \cite[Section 4.2]{dom}. Our problem prescribes the \emph{exact} set of consecutive rows. The construction uses private columns to break every other row simultaneously.

Put one row per edge $e$ and one column per step in a binary matrix recording $D_e$. By Lemma~\ref{l:return} a level collides exactly when its row is consecutive. Restricted to the columns $T_{X_u}$ each row has ones exactly at the two endpoints. Hence the active edges must lie in the path on the ordered vertex markers.

Conversely every column is supported on a subset of a star. Indeed changes in a hidden $X_u$ occur only on its incident edges, changes in $Z_e$ only on $e$, and a clause involving both uses $u\in e$. A slack bit changes only when the count of true occurrences changes. In particular $T_{Z_e},F_{Z_e}$ are private to $e$, and the reference is in no row.

List the edges of a prescribed linear forest path by path in traversal order. On these rows each column has empty support, belongs to one row, or belongs to two successive rows. Put the columns private on the restricted rows to the first row first, then those shared with the next row, then the private columns of that row, and continue. All selected rows are intervals. Append all $T_{Z_e}$ of excluded rows, then $\rho$, then their $F_{Z_e}$, then the other empty columns. Every excluded row has a gap at $\rho$. This includes the empty forest and completes the proof of Theorem~\ref{t:forest}.\hfill$\square$

For example, on $K_4$ the three edges of a star cannot all be active. A three-edge path can be prescribed exactly. With just the four vertex markers one would always activate three edges of $K_4$. The extra columns are essential to this construction's control of the excluded rows.

\section{Noise at high volume}
For the framework just constructed, let $\lambda_*$ be the supremum of relative errors $\e/R$ permitting exact recovery of the entire collision relation on winners for every ordering. The decoder knows the ordering and all the labels. The adversary may use different free frames for different drawings. All auxiliary labels are observed under the same pointwise error bound. This is a worst-order model.

\begin{thm}\label{t:coded}
For every instance with at least two levels and $B=10^6(m+1)$,
\[
 \frac12-\frac{16.135}{B}\ \le\ \lambda_*\ \le\
 \frac12+\frac{32.27}{B}.
\]
The lower endpoint is admissible. At the upper endpoint even the yes-or-no question of whether a winning drawing has any collision can fail.
\end{thm}
\begin{proof}
Proposition~\ref{p:variable} and \eqref{eq:cost} give the first assertion, with strict slack. For an exact return check, store the prefix sign sum and all prefix row sums. Two labels coincide precisely when these integer vectors agree. Global reversal preserves equality. The geometry excludes additional collisions.

For the converse, choose distinct edges $e,f$. Both have disagreement sets made up of whole step pairs. Put all pairs of $D_e$ first. The pair for $Z_f$ and the slack pairs of its padded clause $(\neg Z_f\lor A_f\lor A_f)$ are private to $f$. In that fibre the true count moves between 3 and 2, changing both slack bits. Put the $Z_f$ pair next, then the guard pair, which belongs to neither disagreement set. Append all remaining pairs, including the private slack pairs, and the reference last. Keep every pair adjacent internally. Thus $D_e$ is an interval and $D_f$ has a gap.

Take one normalized model in each fibre. Orient each pair in the order so that the first model reads $(+,-)$ on it. The second model has either that order of signs or its reverse. Both placements use this very same order. Fix identical favourable base and height choices. In the ideal quarter-turn drawing write $Ru$ for the starting point and $J$ for a positive quarter turn. After whole pairs the two chains are both at $Ru$. At intermediate labels their difference is zero or $2RJu$. At the last reference they agree. Translate the second placement by $RJu$. Every ideal pair of corresponding labels, including the coincident auxiliary choices across drawings, is now separated by $R$.

Each actual chain point deviates from its ideal location by less than $32.27R/B$ by \eqref{eq:cost}. Among the auxiliary points only $D$ needs correction. It moves by at most $Qb|E_y|<(252/240)R/(4B)$ from its common ideal position. The poles translate along with the second drawing. Taking midpoints of corresponding actual labels therefore gives a common observation with error at most $R(1/2+32.27/B)$. Exactly one drawing has a collision by Lemma~\ref{l:return}.
\end{proof}
The result gives an asymptotically sharp relative scale, leaving the exact finite threshold open. A different question would give the decoder just an anonymous distance, or allow unknown perturbations of the bar lengths.

\section{Verification and scope}\label{s:verify}
\HH{Observation model.} Open \texttt{ConstructionVerified.lean} with Lean 4.36.0 \cite{lean} and Mathlib v4.36.0 \cite{ml}. In \texttt{SignedWalk.Circle}, the result \texttt{AngleScale.\allowbreak exact\_threshold} formalizes Theorem~\ref{t:exact} for arbitrary $R>0$ and $0<\theta<\pi$, with or without a noisy centre. One decoder must work in every isometric placement into the given observation space, which is assumed to admit such a placement. In particular the ambient plane is allowed.

\HH{From bars to volume.} In the subnamespace \texttt{Radix.Physical}, a raw configuration stores the chain, its four auxiliaries and the poles in $k+2$ real coordinates. The anchor for $V_0$ duplicates a reference to the same vertex. The predicates \texttt{Direct.Valid} and \texttt{Along} prescribe the anchor distances and all remaining bars. The predicate \texttt{Collision} tests failure of injectivity on the actual labels, including poles and auxiliaries, with $V_0$ counted once.

The function \texttt{rawVol} takes the real value of Lebesgue measure of the convex hull of those points. \texttt{StandardVol.volume\_simplex} in the namespace \texttt{SignedWalk} establishes the standard simplex formula by slicing. In \texttt{Radix}, the theorem \texttt{Measure.laws} supplies monotonicity on the bounded sets used here, additivity across null overlaps and the determinant formula. \texttt{Physical.compare} compares this measure to the coded threshold. The intermediate area expression serves as a score. The final result requires no abstract volume assumption or general identification of polygon area with a trapezoid functional.

\HH{Direct classes and rigidity.} \texttt{Direct.related\_iff} characterizes equivalence by a distance-preserving affine map whose linear part has determinant $+1$. The formal normalization uses translations and reflections. \texttt{Direct.put\_bijective} proves existence and uniqueness of a pinned representative. The volume is invariant under transport, and \texttt{Physical.orbitTags} identifies each winning quotient with four Boolean coordinates. Theorem \texttt{Physical.classification} combines this count with an integer scale, a common threshold, distinct order-independent volumes, exhaustion of all winners and the collision classification. A linear forest is represented as a subgraph of a path on all vertices, with isolated vertices allowed. The theorem \texttt{Direct.Flex.encoded\_rigidity} separately verifies that every infinitesimal motion preserving the bars preserves every pairwise squared distance to first order, with no fixed velocities.

\HH{Size and angles.} The type counts are checked by \texttt{Codes.Graph.Census.counts}. In \texttt{Radix}, \texttt{Size.binary\_data} bounds the scale and the integers in every order for any $b_0$ satisfying $m<2^{b_0}$. Its predicate \texttt{Fits} at exponent $s$ means a positive integer at most $2^s$, hence at most $s+1$ binary digits. The theorem \texttt{Physical.polynomial\_classification} combines the polynomial bounds with the direct-class result using $b_0=m$. In the same namespace, \texttt{Trig.theta\_formula}, \texttt{Trig.actual\_length} and \texttt{Trig.total\_budget} identify the angle sum, the physical chord and the strict $32.27/B$ budget. The real error tests also have formal proofs.

\HH{Noise and recovery for a known order.} In \texttt{SignedWalk.Circle.\allowbreak VariableAngle}, the theorems \texttt{variable\_gap} and \texttt{near\_quarter} prove Proposition~\ref{p:variable}. The theorem \texttt{Radix.\allowbreak NoiseSup.\allowbreak supremum} bounds the supremum for all orders at a common admissible offset and scale. The observer sees the poles and four auxiliary labels as well as the chain. The target relation is on the chain, since other collisions have been excluded on winners. The noise statement uses normalized winning placements in a free isometric frame, with \texttt{standard} providing the Euclidean instance. The gap between the endpoints in Theorem~\ref{t:coded} is $48.405/B$. 

\HH{Graph and encoding.} In \texttt{Radix.DTree}, \texttt{construction} proves the initial clique and the exact earlier neighbours of each further vertex. The results \texttt{card\_bar}, \texttt{placementEquiv}, \texttt{simplex} and \texttt{rigidity} give the edge count, the bijection with the original bar equations, independent directions and infinitesimal rigidity. In \texttt{Radix.Serial}, \texttt{decode\_append} proves the decoding statement. The theorem \texttt{decoded\_instance} recovers every labelled bar with its correct length, without duplicate endpoint pairs.

\HH{Arithmetic and scope.} In \texttt{Radix.Size}, \texttt{ProdCost.column\_cost} accounts for the padded products. \texttt{Work.correct} proves integer rounding by binary trials. \texttt{Work.safeguards} bounds the registers, and \texttt{Work.packet\_eq} identifies the integer output with the geometric instance. The joint theorem \texttt{Work.build} proves both bounds in Proposition~\ref{p:time} in the stated cost model, for the same scale, threshold and collision classification. \texttt{Work.launch\_correct} gives an integer evaluator with supplied layouts. The register tariff, direct access to incidence data and the control allowances are conventions of this model. The interface uses fixed integer tables, exact label comparisons and a valid enumeration. Constructing the indexing scheme from a different graph file format and measuring a compiled program on specific hardware are outside these claims.

\HH{Reproduction.} The \href{https://github.com/cedredany-cyber/circular-chain-collisions}{public proof repository} contains the 126 Lean modules, build instructions and the axiom report. The verification entry point imports the complete development. The checker replayed each module separately. The 489 axiom reports cover 466 distinct declarations, including auxiliary lemmas. They list only dependencies from \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
\par\smallskip
\noindent\textbf{Proof revision.} \href{https://github.com/cedredany-cyber/circular-chain-collisions/tree/4b95dc3c4ea4a2bb9f0c02356d8d1dfda0a6123d}{\texttt{4b95dc3c4ea4a2bb9f0c02356d8d1dfda0a6123d}}.\par
\HH{Author's declaration and AI contributions.} Daniel Kanaan chose the questions, directed the investigation and asked for counterexamples, checks against earlier work and formal verification. OpenAI ChatGPT and Codex generated the mathematical arguments, the proofs, the programs, the Lean formalizations and the text. They also carried out the computational checks and literature searches. Daniel Kanaan reports no personal understanding of the proofs and has not verified them himself. There has been no independent human review. The formal checks cover the statements specified above. Whether those statements faithfully capture every claim in this manuscript remains a question for independent review.


\begin{thebibliography}{99}\small
\setlength{\itemsep}{2pt}
\bibitem{singer} A. Singer, \href{https://doi.org/10.1016/j.acha.2010.02.001}{Angular synchronization by eigenvectors and semidefinite programming}, Appl. Comput. Harmon. Anal. 30 (2011), 20--36.
\bibitem{z2} M. Cucuringu, \href{https://doi.org/10.1093/comnet/cnu050}{Synchronization over $\mathbb Z_2$ and community detection in signed multiplex networks with constraints}, J. Complex Networks 3 (2015), 469--506.
\bibitem{lenz} A. Lenz, R. Bitar, A. Wachter-Zeh and E. Yaakobi, \href{https://doi.org/10.1109/TIT.2023.3279768}{Function-correcting codes}, IEEE Trans. Inform. Theory 69 (2023), 5604--5618. \href{https://arxiv.org/abs/2102.03094}{arXiv:2102.03094}.
\bibitem{phase} M. Cucuringu and H. Tyagi, \href{https://jmlr.org/papers/v21/18-143.html}{Provably robust estimation of modulo 1 samples of a smooth function with applications to phase unwrapping}, J. Mach. Learn. Res. 21 (2020), no.~32, 1--77.
\bibitem{fekete} Z. Fekete, T. Jord\'an and V. E. Kaszanitzky, \href{https://doi.org/10.1007/s00373-013-1390-0}{Rigid two-dimensional frameworks with two coincident points}, Graphs Combin. 31 (2015), 585--599.
\bibitem{guler} H. Guler and B. Jackson, \href{https://doi.org/10.1007/s00373-022-02540-9}{Coincident rigidity of 2-dimensional frameworks}, Graphs Combin. 38 (2022), article 128.
\bibitem{cru} J. Cruickshank, \href{https://hexagonmath.org/2611.00140v2}{Vertex splitting, global rigidity and nondegenerate equilibrium stresses}, Hexagon 2611.00140v2 (2026). \href{https://arxiv.org/abs/2611.10919}{arXiv:2611.10919}.
\bibitem{gtt} S. J. Gortler, L. Theran and D. P. Thurston, \href{https://doi.org/10.1017/fms.2019.16}{Generic unlabeled global rigidity}, Forum Math. Sigma 7 (2019), e21.
\bibitem{alegria} C. Alegr\'ia, M. Borrazzo, G. Da Lozzo, G. Di Battista, F. Frati and M. Patrignani, \href{https://doi.org/10.1016/j.ejc.2023.103806}{Testing the planar straight-line realizability of 2-trees with prescribed edge lengths}, European J. Combin. 119 (2024), 103806.
\bibitem{chen} H. Chen, \href{https://mathoverflow.net/questions/124854/}{Graph drawing maximizing the volume of the convex hull}, MathOverflow question 124854 (18 March 2013).
\bibitem{self} D. Kanaan, \emph{Programming convex hull volumes and their multiplicities on weighted $d$-trees}, unpublished companion manuscript, Theorem B. Section~2 here gives the construction needed in this paper.
\bibitem{aspnes} J. Aspnes, T. Eren, D. K. Goldenberg, A. S. Morse, W. Whiteley, Y. R. Yang, B. D. O. Anderson and P. N. Belhumeur, \href{https://doi.org/10.1109/TMC.2006.174}{A theory of network localization}, IEEE Trans. Mobile Comput. 5 (2006), 1663--1678.
\bibitem{eln} M. E.-Nagy, M. Laurent and A. Varvitsiotis, \href{https://doi.org/10.1007/978-3-319-00200-2_7}{Complexity of the positive semidefinite matrix completion problem with a rank constraint}, in \emph{Discrete Geometry and Optimization}, Fields Inst. Commun. 69 (2013), 105--120. See also \href{https://arxiv.org/abs/1203.6602}{arXiv:1203.6602}, Remark 3.1.
\bibitem{tseitin} G. S. Tseitin, \href{https://doi.org/10.1007/978-3-642-81955-1_28}{On the complexity of derivation in propositional calculus}, in \emph{Automation of Reasoning}, vol.~2, Springer (1983), 466--483.
\bibitem{sinz} C. Sinz, \href{https://doi.org/10.1007/11564751_73}{Towards an optimal CNF encoding of Boolean cardinality constraints}, CP 2005, Lecture Notes in Comput. Sci. 3709 (2005), 827--831.
\bibitem{bh} G. Berbeglia and G. Hahn, \href{https://doi.org/10.1016/j.dam.2009.03.003}{Counting feasible solutions of the traveling salesman problem with pickups and deliveries is $\#\mathrm{P}$-complete}, Discrete Appl. Math. 157 (2009), 2541--2547. See also \href{https://biblos.hec.ca/biblio/theses/002650.PDF}{G. Berbeglia, Complexity Analyses and Algorithms for Pickup and Delivery Problems}, HEC Montr\'eal (2009), Theorem~5, pp.~43--44.
\bibitem{dns} S. Dewar, A. Nixon and B. Smith, \href{https://arxiv.org/abs/2602.20766}{The $d$-dimensional realisation number of a rigid graph}, \mbox{arXiv:2602.20766} (2026).
\bibitem{bl} K. S. Booth and G. S. Lueker, \href{https://doi.org/10.1016/S0022-0000(76)80045-1}{Testing for the consecutive ones property, interval graphs, and graph planarity using PQ-tree algorithms}, J. Comput. System Sci. 13 (1976), 335--379.
\bibitem{dgn} M. Dom, J. Guo and R. Niedermeier, \href{https://doi.org/10.1016/j.jcss.2009.07.001}{Approximation and fixed-parameter algorithms for consecutive ones submatrix problems}, J. Comput. System Sci. 76 (2010), 204--221.
\bibitem{dom} M. Dom, \href{https://fpt.akt.tu-berlin.de/publications/theses/dom08.pdf}{Recognition, Generation, and Application of Binary Matrices with the Consecutive-Ones Property}, doctoral dissertation, Friedrich-Schiller-Universit\"at Jena (2008), revised 2 June 2010, Section~4.2.
\bibitem{lean} L. de Moura and S. Ullrich, \href{https://doi.org/10.1007/978-3-030-79876-5_37}{The Lean 4 theorem prover and programming language}, CADE 28 (2021), 625--635.
\bibitem{ml} The mathlib Community, \href{https://doi.org/10.1145/3372885.3373824}{The Lean mathematical library}, CPP 2020, ACM (2020), 367--381.
\end{thebibliography}
\end{document}